\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Sharp spectral tails for local energy in free scalar fields\\
under spatial and spacetime sampling}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
\date{25 December 2026 (Revision 2)}
\begin{document}
\maketitle
\begin{abstract}
We give a nonasymptotic spectral-tail upper bound for the actual spatially smeared local energy of the massless free scalar derivative field in \(1+1\) dimensions. For a compactly supported Gevrey-\(s\) weight, \(s>1\), the positive tail is bounded by \(C\exp(-c E^{1/s})\) in the vacuum and uniformly over normal states with a controlled stretched-exponential moment of the total global energy. In particular the estimate holds for all states in a fixed global-energy cutoff, with no particle-number restriction despite the gapless infrared spectrum. The key is a weighted quadratic Fock mapping estimate: transport has an energy-relative bound independent of particle count, while weighted pair-kernel bounds and exact commutators provide the same control for creation and annihilation. For every \(s>1\) and fixed nontrivial compact observation interval we construct a nonnegative Gevrey-\(s\) weight which admits no positive-tail upper estimate with a strictly larger stretch exponent. Positivity of its Fourier transform permits a true two-particle path lower bound on the even spectral moments. We extend the weighted method to the actual minimally coupled massive or massless free scalar in every spatial dimension $d\ge2$ with compact spacetime smearing: temporal Gevrey regularity suffices with any smooth compact spatial weight, essential self-adjointness follows on the physical Fock core, and the uniform energy-capped tail has the same exponent. Almost opposite momenta with a fixed small transverse mismatch retain a positive pair path despite the complete energy-density cancellation. For explicit weights, two-sided exponential-power probability bounds hold at every sufficiently large energy, by a moment ratio argument without assuming moment determinacy. Finally the complete-density vacuum variance in the sharp-time limit grows as $\log(1/\ell)$ for $d=2$ and $\ell^{-(d-2)}$ for $d>2$ with exact leading constants. These are fixed-support spectral estimates, not a pointwise asymptotic tail constant or a higher-dimensional sharp-time operator-existence claim.
\end{abstract}

\section{Question and scope}
Probability laws for individual local stress-tensor measurements in the vacuum can differ strikingly from Gaussian laws. Fewster, Ford and Roman \cite{ffr} obtain a shifted Gamma law for Gaussian sampling in two-dimensional conformal field theory; Fewster and Hollands \cite{fhprob} derive explicit laws for further sampling families using moment-generating and conformal methods. Compact finite-duration sampling in free fields has been investigated through high-order moment methods by Fewster and Ford \cite{ff15}. Here the narrower but exact question is which positive spectral-tail power is guaranteed by a fixed compact Gevrey class in the actual massless free field in \(1+1\) dimensions, and whether a finite global-energy cutoff suffices even for arbitrarily many soft particles. The quantum energy inequality \cite{fhqei} bounds the negative spectral support; it alone does not bound the positive tail.

Our use of the existing chiral stress tensor and its quadratic kernels is not a new field construction. We give an energy-weighted Fock proof independent of large-order Wick graph counting, and an explicit compact weight for which a faster stretched-exponential power is impossible. This is a spectral measure of the \emph{local stress tensor itself}, not the spectral tail of the global Hamiltonian in a vector created by a bounded local operator.

Consider the massless scalar derivative field on the line, so no scalar infrared zero mode is required. Its independent right and left chiral components are standard \(c=1\) free-current stress tensors. For real \(f\in C_c^\infty(\mathbb R)\) define
\[
 H_f=T_R(f)+T_L(f),\qquad T(f)=T_R(f)
\]
in a convention where the two chiral terms are the energy-density contributions at time zero. They strongly commute, with product vacuum. The Fourier convention is \(\widehat f(q)=\int f(x)e^{-iqx}\,dx\). On one chiral symmetric Fock space over \(L^2(\mathbb R_+,dk)\), put \(P=d\Gamma(k)\), the positive global chiral energy. On smooth compact momentum finite-particle test vectors, including the vacuum, the usual normal-ordered quadratic expression is
\begin{equation}\label{eq:w}
 T(f)=d\Gamma(A)+\tfrac12(C_B^\dagger+C_B),\quad
 C_B=\int\overline{B(k,l)}a(k)a(l)\,dk\,dl,
\end{equation}
\[
 A(k,l)=\frac{\sqrt{kl}}{2\pi}\widehat f(k-l),\qquad
 B(k,l)=-\frac{\sqrt{kl}}{2\pi}\widehat f(k+l).
\]
We work with the standard self-adjoint smeared chiral stress tensor (smooth compact line smearing becomes smooth circle vector-field smearing via the Cayley transform; see \cite{fhprob}). Smooth finite-particle wavefunctions of compact momentum support away from zero are in its smooth conformal-energy domain: the one-particle Möbius generators act by differential operators in momentum, preserving that test class. On them the displayed kernels follow by Wick smearing of the free current. The finite-particle approximations used below are in this domain; the bounds and graph closure then identify actual operator powers. We do not infer self-adjointness or absence of a spectral measure solely from a formal equal-time variance calculation in higher dimensions.

\begin{theorem}[Upper estimate and optimal class exponent]\label{thm:main}
Let \(s>1\), \(p=1/s\). Suppose \(f\) is real, nonnegative, compactly supported and Gevrey-\(s\), so
\[
 |\widehat f(q)|\le C_0 e^{-\alpha |q|^p}
\]
for some \(C_0,\alpha>0\). Fix \(0<\lambda_0<\alpha\). There exist constants \(D,C,c>0\) depending on the weight and \(\lambda_0,s\), not on the state, such that for any vector \(\xi\in\mathcal D(e^{\lambda_0P^p})\) and integer \(n\ge1\),
\begin{equation}\label{eq:main}
 \norm{T(f)^n\xi}\le D^n(n!)^s \norm{e^{\lambda_0P^p}\xi}.
\end{equation}
In particular if \(\Tr\rho e^{2\lambda_0 P^p}\le K\), the positive spectral tail is \(\Tr\rho\,\mathbf1_{[E,\infty)}(T(f))\le K C e^{-c E^p}\). For the full physical local energy \(H_f\), the same type of bound holds with \(P=P_R+P_L\) in the hypothesis, including entangled states. For every \(s>1\) and any fixed observation interval with nonempty interior, there is a nonzero nonnegative compact Gevrey-\(s\) weight supported in it for which no bound \(C'e^{-c'E^\gamma}\) with \(\gamma>p\) holds for the vacuum positive spectral tail of either \(T(f)\) or \(H_f\).
\end{theorem}
The upper estimate is uniform on a hard global-energy cap \(E_0\) by taking \(K=e^{2\lambda_0 E_0^p}\). There is no infrared particle-number assumption. The lower assertion is an optimal \emph{exponent over the class}, not a lower bound for every weight or an exact tail equivalent at every energy.

\section{Transport in weighted global-energy norm}
We use the nonnegative power of the total particle energy, not a sum of single-particle powers. On the \(N\)-particle sector put \(P_k=\sum_i k_i\). Write the transport using signed displacement \(q\):
\[
 S_q\xi(k)=\sum_i\sqrt{k_i(k_i-q)}\,
  \mathbf1_{k_i-q>0}\,\xi(k-qe_i).
\]
Then \(d\Gamma(A)=\int \widehat f(q)S_q\,dq/(2\pi)\) on the test vectors. From Cauchy--Schwarz in the particle index,
\begin{align*}
 |S_q(1+P)^{-1}\xi(k)|^2
 \le P_k\sum_i \frac{(k_i-q)\mathbf1_{k_i-q>0}}
                  {(1+P_k-q)^2}|\xi(k-qe_i)|^2 .
\end{align*}
In each term change variables \(l=k-qe_i\). Where it contributes, \(P_k=P_l+q\ge0\); discarding additional coordinate restrictions after the change makes the sum of the \(l_i\) equal to \(P_l\). Thus on every sector, and hence on their direct sum,
\begin{equation}\label{eq:disp}
 \norm{S_q(1+P)^{-1}}^2
 \le\sup_{y\ge0,\,y+q\ge0}\frac{(y+q)y}{(1+y)^2}
 \le 1+|q|.
\end{equation}
In particular there is no factor of the particle number in \eqref{eq:disp}.

Let \(0\le\lambda<\lambda'\le\lambda_0\), \(\eta=\lambda'-\lambda\). Because \(0<p<1\),
\[
 |(y+q)^p-y^p|\le|q|^p \quad(y,y+q\ge0).
\]
For fixed \(q\), the ratio of weights at output and input energy is a multiplication operator depending only on total energy, since all terms have the same displacement \(q\). Using \eqref{eq:disp}, Minkowski's integral inequality, and the finite constant
\[
 A_0=\frac1{2\pi}\int_{\mathbb R}(1+|q|)^{1/2}
                |\widehat f(q)|e^{\lambda_0|q|^p}dq ,
\]
we obtain
\begin{equation}\label{eq:transport}
 \norm{e^{\lambda P^p}d\Gamma(A)\xi}
 \le A_0\,\sup_{y\ge0}(1+y)e^{-\eta y^p}
                           \norm{e^{\lambda'P^p}\xi}.
\end{equation}
The supremum is bounded by \(1+(s/(e\eta))^s\), from differentiation of \(y e^{-\eta y^p}\). Absolute values of \(\widehat f\) have been used, so sign changes of the Fourier transform pose no problem in this upper estimate.

\section{Energy-relative pair bounds without a particle cap}
A pair creation estimate using only a particle-number operator would not suffice for a gapless global-energy cutoff. The low-momentum factors in the physical stress-tensor kernel are essential.

\begin{lemma}\label{lem:pair}
For a symmetric kernel \(B_*\) let
\[
 b_0=\norm{B_*(k,l)/\sqrt{kl}}_{\rm HS},\quad
 b_1=\norm{B_*(k,l)/\sqrt{k}}_{\rm HS},\quad
 b_2=\norm{B_*}_{\rm HS}
\]
all be finite. On the finite-particle test domain, with \(C=C_{B_*}\),
\begin{align}
 \norm{C\xi}&\le b_0\norm{P\xi},\label{eq:ann}\\
 \norm{C^\dagger\xi}^2
 &\le b_0^2\norm{P\xi}^2+4b_1^2\langle\xi,P\xi\rangle+
       2b_2^2\norm{\xi}^2.\label{eq:cre}
\end{align}
\end{lemma}
\begin{proof}
In the \(N\)-particle input sector the result of annihilation is \(\sqrt{N(N-1)}\) times contraction with the first two variables. Weighted Cauchy--Schwarz on those variables gives a squared norm no greater than
\[
 b_0^2 N(N-1)\int k_1k_2|\xi_N(k)|^2d^Nk
 =b_0^2\int\Big(P_k^2-\sum_i k_i^2\Big)|\xi_N(k)|^2d^Nk.
\]
This is bounded by \(b_0^2\norm{P\xi_N}^2\); sectors add orthogonally. The CCR yield the exact identity
\[
 [C,C^\dagger]=4d\Gamma(B_*B_*^\dagger)+2\norm{B_*}_{\rm HS}^2\mathbf1.
\]
For the one-particle form, \(B_*B_*^\dagger\le b_1^2 k\), since \(k^{-1/2}B_*\) is Hilbert--Schmidt, so \(B_*^\dagger v\) has norm at most \(b_1\norm{\sqrt{k}v}\). The commutator and \eqref{eq:ann} prove \eqref{eq:cre}. The identities can first be computed for finite-rank smooth kernel approximations and finite-particle vectors. Truncation and approximation in the three weighted Hilbert--Schmidt norms, with the bounds just obtained, extend them in form and norm to the stated kernels. In particular \(\norm{C^\dagger\xi}\le (b_0^2+4b_1^2+2b_2^2)^{1/2}\norm{(1+P)\xi}\).
\end{proof}

Apply this lemma to the absolute kernels \(|B|\) and \(B_\lambda^+=|B(k,l)|e^{\lambda_0(k+l)^p}\). For the latter, the squares of the three norms are bounded respectively by \(C_0^2/(4\pi^2)\) times the convergent integrals
\[
 \int_0^\infty z e^{-2(\alpha-\lambda_0)z^p}dz,\quad
 \frac12\int_0^\infty z^2 e^{-2(\alpha-\lambda_0)z^p}dz,\quad
 \frac16\int_0^\infty z^3 e^{-2(\alpha-\lambda_0)z^p}dz.
\]
They follow by changing variables \(z=k+l\), using the actual \(\sqrt{kl}\) of the kernel. Thus the soft-momentum denominator causes no infrared divergence. Under weighted conjugation the creation term changes energy \(y\) to \(y+k+l\); its weight ratio is at most \(e^{\lambda_0(k+l)^p}\). The annihilation ratio is at most one. More precisely the weighted creation action is pointwise dominated by the pair creation action for \(B_\lambda^+\) on \(e^{-\eta P^p}|e^{\lambda'P^p}\xi|\), and similarly annihilation by the one for \(|B|\). Here absolute values are taken in the symmetric Fock coordinate wavefunctions; their energy norms are unchanged. This is a norm comparison via kernels, not an operator-order statement. Lemma~\ref{lem:pair} bounds both by the same input supremum as in \eqref{eq:transport}.

Combining all terms yields a constant \(C_f\) independent of energy and particle count such that
\begin{equation}\label{eq:mapping}
 \norm{e^{\lambda P^p}T(f)\xi}\le
 C_f [1+(s/(e\eta))^s]\norm{e^{\lambda' P^p}\xi}.
\end{equation}
It initially holds on finite-particle smooth compact momentum vectors. For arbitrary \(\xi\) in the weighted domain, truncate particle number and momenta and smooth to approximate in the input weighted norm. The actual self-adjoint \(T(f)\) is closed; both the unweighted images and their output-weighted images are Cauchy by \eqref{eq:mapping}, and closedness of the output weight identifies the limit. Thus \eqref{eq:mapping} holds on the full input domain without any particle-count bound.

\section{Proof of the upper spectral-tail law}
For a given \(n\), set \(\lambda_j=\lambda_0(1-j/n)\) for \(j=0,\ldots,n\). Applying \eqref{eq:mapping} successively shows actual membership in the domains at every step and gives
\[
 \norm{T(f)^n\xi}\le [C_f(1+(sn/(e\lambda_0))^s)]^n
        \norm{e^{\lambda_0P^p}\xi}.
\]
Since \(n^n\le e^n n!\), this is \eqref{eq:main}. For a normal state with the stated weighted trace moment, sum the squared norm estimates over its spectral decomposition. By the spectral theorem and Markov,
\[
 \Tr\rho\,\mathbf1_{[E,\infty)}(T(f))
 \le K D^{2n}(n!)^{2s} E^{-2n}.
\]
Choose \(n=\lfloor(E/(2D))^{1/s}\rfloor\) at large \(E\) and use \(n!\le n^n\). The right-hand side is at most \(K2^{-2n}\); constants take care of small \(E\). For the full energy in arbitrary states the commuting joint spectral event \(T_R+T_L\ge E\) is contained in the union of \(T_R\ge E/2\) and \(T_L\ge E/2\). The two marginal weighted moments are bounded by \(K\) when the total positive energy \(P_R+P_L\) obeys the hypothesis, since the global chiral energies strongly commute. This proves the full upper estimate without assuming an uncorrelated input.

\section{Construction proving the optimal stretch exponent}
Let \(s>1\). First work in an interval centered at zero, small enough to be contained in the given observation interval after translation; spatial translations preserve the vacuum law. Choose a nonnegative even nonzero compact Gevrey-\(s\) bump \(\chi\) with sufficiently small support. For example set
\[
 \chi(x)=\begin{cases}
 \exp[-(1-x^2/b^2)^{-1/(s-1)}],& |x|<b,\\
 0,& |x|\ge b .
 \end{cases}
\]
For endpoint distance \(d_x>0\), a complex disk of radius \(c_s d_x\) has the real part of the exponent's positive inverse power bounded below by a positive multiple of \(d_x^{-1/(s-1)}\). Choose \(c_s>0\) small so that the argument of \(1-z^2/b^2\) stays sufficiently small for this power. Cauchy estimates bound derivatives by \(n!(c_s d_x)^{-n}\exp(-c d_x^{-1/(s-1)})\). Maximizing over \(d_x\) and using Stirling gives \(C^{n+1}(n!)^s\), with the interior analytic part harmless. The zero extension is smooth because each such bound at fixed \(n\) tends to zero at the endpoints. Integration by parts optimized over \(n\) gives Fourier decay \(C e^{-\alpha|q|^{1/s}}\).

Set \(\psi=\chi*\chi\), supported in the given interval (take \(b\) small). Thus \(\psi\ge0\) and \(\widehat\psi=|\widehat\chi|^2\ge0\), with \(\widehat\psi(0)>0\). For some \(a>0\), take \(P_j=2^jP_0\) and \(a_j=\kappa e^{-aP_j^p}\), where \(\kappa>0\) makes \(\sum_j a_j\le1/2\). Define
\begin{equation}\label{eq:weight}
 f(x)=\psi(x)\left(1+\sum_{j\ge1}a_j\cos(P_jx)\right).
\end{equation}
It satisfies \(f\ge\psi/2\ge0\), and
\[
 \widehat f(q)=\widehat\psi(q)+\tfrac12\sum_j a_j
         [\widehat\psi(q-P_j)+\widehat\psi(q+P_j)]\ge0 .
\]
If \(|\widehat\psi(q)|\le C e^{-\alpha_* |q|^p}\), choose \(\alpha'<\min(a,\alpha_*)\). Subadditivity of the power yields a bound \(C'e^{-\alpha'|q|^p}\) for the sum, because the leftover coefficients are summable as \(\sum_j e^{-(a-\alpha')P_j^p}\). The series converges with every derivative; integrating \(|q|^n e^{-\alpha'|q|^p}\) and using Gamma/Stirling bounds proves the Gevrey-\(s\) estimate on \(f\) itself. Choose a fixed \(b_0>0\), \(b_0<P_0/8\), with \(\widehat\psi\ge c_0>0\) on \([-2b_0,2b_0]\). Since every summand is nonnegative,
\begin{equation}\label{eq:bands}
 \widehat f(q)\ge (\kappa c_0/2)e^{-aP_j^p}\quad
           \text{for }|q-P_j|\le2b_0 .
\end{equation}
This explicitly realizes geometric Fourier bands of local positive lower size; it does not assume a zero-free Fourier tail.

\section{True two-particle path and the spectral lower obstruction}
A number rotation \(a(k)\mapsto ia(k)\) reverses the sign of both pair terms but leaves transport and the vacuum unchanged. For the \(f\) in \eqref{eq:weight}, all the resulting kernels in \eqref{eq:w} are nonnegative in the real symmetric Fock coordinate realization. Each operator application then maps nonnegative wavefunctions to nonnegative wavefunctions. This property extends through the weighted-domain approximation in \eqref{eq:mapping}: nonnegative wavefunctions can be approximated by nonnegative smooth truncated ones, and the nonnegative cone is norm closed. Hence positive paths can be retained in actual vector powers, rather than in a formal expansion with cancellations.

For \(m\ge1\), consider the path in \(T(f)^m\Omega\) that creates a pair at the first step and applies only \(d\Gamma(A)\) for the next \(m-1\) steps. It is bounded from below pointwise by its restriction to both momenta in
\[
 K_j=[P_j/2-b_0/2,\,P_j/2+b_0/2].
\]
The initial two-particle wavefunction in the standard Fock normalization is the now positive \(B/\sqrt2\). By \eqref{eq:bands} it is at least \(c_2 P_j e^{-aP_j^p}\) on \(K_j^2\) (the constant is independent of \(j\)). The transport kernel restricted to \(K_j\times K_j\) is at least \(c_3P_j\), using \(\widehat f\ge\widehat\psi\ge c_0\) at small difference. Retain one of the two nonnegative transport terms at each step; its integration over \(K_j\) multiplies the uniform lower bound by at least \(b_0 c_3P_j\). Thus for constants \(c_4,c_5>0\),
\begin{equation}\label{eq:lowernorm}
 \norm{T(f)^m\Omega}^2
 \ge c_4 c_5^{2m}P_j^{2m}e^{-2aP_j^p}.
\end{equation}
These are actual spectral even moments by self-adjointness and \eqref{eq:main}. In the full two-chiral theory rotate each chirality and retain this path while the other remains vacuum; the full operator also preserves the nonnegative cone. Inequality \eqref{eq:lowernorm} therefore holds for \(H_f\) as well.

Choose \(P_j\in[P_*/2,P_*]\) for the maximizer \(P_*=(m/(ap))^{1/p}\) of \(P^{2m}e^{-2aP^p}\), for all sufficiently large \(m\). The dyadic loss in the power is at most \(4^m\) and damping is no worse. Substitution and Stirling, together with \((2m)!\le 4^m(m!)^2\), give
\[
 \int E^{2m}\,d\mu(E)\ge c_6 c_7^{2m}((2m)!)^s .
\]
The nonnegative smooth compact smearing has a finite QEI bound on the negative support \cite{fhqei}; for example \(\int |(\sqrt f)'|^2<\infty\) follows from \(f'^2\le2\norm{f''}_\infty f\) and compact support. The QEI applies to the standard self-adjoint chiral observable and its full sum. If the positive spectral tail were bounded by \(C'e^{-c'E^\gamma}\) with \(\gamma>p\), integration of the positive moments and the bounded negative support would imply, by the Gamma integral and Stirling, an upper moment estimate \(C''D'^{2m}((2m)!)^{1/\gamma}\). Since \(1/\gamma<s\), this contradicts the norm lower bound. This proves the remaining assertion of Theorem~\ref{thm:main}.

\section{What the exponent does and does not say}
For this physical measurable local energy the compact sampling's Gevrey exponent determines an attainable class-wise tail power. The upper law remains valid for global-energy-cutoff states containing arbitrarily many soft particles because the physical pair kernel has the correct infrared factors. The weighted global-energy hypothesis cannot be replaced in our proof by only a finite mean energy, and no such replacement is asserted. The lower result exhibits actual weights obstructing improvement of the exponent, but not a uniformly matching pointwise lower exponential, fitted distribution, or tail constant. The preceding chiral argument alone does not cover massive scalar fields or higher dimensions; the next sections give a separate spacetime-smeared extension and a precise sharp-time variance obstruction. Interacting fields remain outside the scope. Nor does divergence of a formal vacuum variance alone imply absence of an operator or a spectral probability measure. The weight in this proof is strictly spatial for the free chiral line; realistic detector bandwidth, coupling, and calibration are separate questions.

\section{Higher-dimensional spacetime averages of the full energy density}
\label{sec:higher}
The preceding argument can be extended beyond chiral models, but the new
transport bound must allow direction-dependent energy changes and the pair
kernel must retain the cancellation between the time and space derivatives.
Fewster and Ford \cite[Sec.~III, Eqs.~(21)--(22)]{ffspace} analyze spacetime-averaged vacuum moments in
four dimensions, chiefly for the squared time derivative. They identify the
late-moment stretch exponent associated with temporal sampling, in contrast
to worldline-only sampling, and discuss approximate probability tails and
moment determinacy. That exponent is not claimed novel here. Our question is
whether a rigorous two-sided tail bound for actual spectral probabilities,
with an upper estimate uniform on arbitrary total-energy-capped states,
holds for the full canonical energy density. We establish it in all spatial
dimensions $d\ge2$ and at every fixed mass $m\ge0$, without any spatial Gevrey
condition for the upper estimate. We also quantify the singular sharp-time
variance limit for the full density, where cancellation changes the answer.

Use the standard scalar Fock representation over $L^2(\mathbb R^d,d^dk)$,
$\omega_k=\sqrt{|k|^2+m^2}$, $P=d\Gamma(\omega)$, and the normalization
$\varphi(t,x)=(2\pi)^{-d/2}\int (2\omega_k)^{-1/2}
[a(k)e^{ik\cdot x-i\omega_kt}+a^\dagger(k)e^{-ik\cdot x+i\omega_kt}]d^dk$.
For real $f\in C_c^\infty(\mathbb R)$ and $g\in C_c^\infty(\mathbb R^d)$ let
\[
 T_{f,g}=\frac12\int dt\,d^dx\,f(t)g(x):[(\partial_t\varphi)^2+
                         |\nabla\varphi|^2+m^2\varphi^2]:.
\]
Here the stress tensor is minimally coupled, not the improved stress tensor.
Using the same quadratic convention as \eqref{eq:w}, the kernels are exactly
\begin{align}
 A(k,l)&=c_d\frac{\omega_k\omega_l+k\cdot l+m^2}{\sqrt{\omega_k\omega_l}}
      \widehat f(\omega_l-\omega_k)\widehat g(k-l),\label{eq:highA}\\
 B(k,l)&=-c_d\frac{\omega_k\omega_l+k\cdot l-m^2}{\sqrt{\omega_k\omega_l}}
      \widehat f(-\omega_k-\omega_l)\widehat g(k+l),\label{eq:highB}
\end{align}
where $c_d=1/[2(2\pi)^d]$; all Fourier transforms use the negative exponent.
In the massless case zero momentum is a null set and all weighted inequalities
below are understood almost everywhere. Direct relativistic energy identities give
\begin{align*}
 0\le\omega_k\omega_l+k\cdot l+m^2&\le 2\omega_k\omega_l,\\
 0\le N(k,l):=\omega_k\omega_l+k\cdot l-m^2
   &=\tfrac12(|k+l|^2-(\omega_k-\omega_l)^2)\le 2\omega_k\omega_l.
\end{align*}
The first upper bound follows from $(k,m)\cdot(l,m)\le\omega_k\omega_l$;
the nonnegativity in the second follows from the unit Lipschitz constant of
$\omega$. This identity is particularly important for nearly opposite momenta.

\begin{theorem}[Global-energy-uniform spacetime tail]\label{thm:higher}
Fix $d\ge2$, $m\ge0$, $s>1$, $p=1/s$, and a nonzero compact real Gevrey-$s$
$f$ with $|\widehat f(\nu)|\le C e^{-a|\nu|^p}$, and any real compact smooth
$g$. There is a unique self-adjoint closure of the quadratic observable on the
finite-particle smooth compact momentum core (momenta away from zero).
For each $0<\lambda_0<a$ there exist constants $D,C,c>0$, independent of the
state, such that
\[
 \|T_{f,g}^n\xi\|\le D^n(n!)^s\|e^{\lambda_0P^p}\xi\|,qquad
 \Tr\rho\,\mathbf1_{[E,\infty)}(|T_{f,g}|)\le KC e^{-cE^p}
\]
for $n\ge1$, $E\ge0$, $\xi\in\mathcal D(e^{\lambda_0P^p})$, and normal states
with $\Tr\rho e^{2\lambda_0P^p}\le K$. In particular no particle-number bound
is required at zero mass. For every fixed compact observation cylinder with
nonempty interior, there exist $f=h^2$ with $h$ smooth compact Gevrey-$s$ and
$g$ smooth compact nonnegative supported in that cylinder such that the actual
vacuum positive-tail probability satisfies, for sufficiently large $E$,
\begin{equation}
          c_1 e^{-C_1 E^p}\le \Pr_\Omega(T_{f,g}\ge E)\le C_2 e^{-c_2 E^p} .
          \label{eq:twotail}
\end{equation}
Moreover the lower bound holds for a choice of spatial $g$ that is fixed
before the temporal modulations are chosen: any nonzero nonnegative compact
smooth $g$ with nonnegative Fourier transform, centered at the origin, suffices.
A translation of the cylinder simply translates the observable and preserves
the vacuum law. The constants need not be uniform as the support shrinks.
\end{theorem}

\subsection{Weighted transport with direction-dependent energy increments}
Put $\eta=\lambda'-\lambda>0$ for weights $0\le\lambda<\lambda'\le\lambda_0$.
For each momentum displacement $q$ define on symmetric wavefunctions
\[
 S_q\xi(k)=\sum_i\sqrt{\omega_{k_i}\omega_{k_i-q}}\,\xi(k-qe_i),
 \qquad P_k=\sum_i\omega_{k_i}.
\]
Cauchy--Schwarz gives a bound $P_k\sum_i\omega_{k_i-q}
|\xi(k-qe_i)|^2/(1+P_{k-qe_i})^2$ on the squared output with input resolvent
$(1+P)^{-1}$. Change the $i$-th variable to $l_i=k_i-q$. Now
$P_k\le P_l+|q|$ in every term, whether or not its energy change equals the
other terms' changes. Summing the $\omega_{l_i}$ yields
\begin{equation}
 \|S_q(1+P)^{-1}\|^2\le\sup_{y\ge0}\frac{(y+|q|)y}{(1+y)^2}
                                    \le1+|q|.\label{eq:highdisp}
\end{equation}
Taking absolute coordinate wavefunctions, weighted transport is dominated by
a constant times the $S_q$ kernel applied to
$e^{-\eta P^p}|e^{\lambda'P^p}\xi|$. Indeed the individual energy change is
$\Delta_i=\omega_{k_i}-\omega_{k_i-q}$ and the weight ratio is bounded by
$e^{\lambda_0|\Delta_i|^p}$. The temporal multiplier $\widehat f(-\Delta_i)$
offsets this factor uniformly; the remaining spatial multiplier is
$|\widehat g(q)|$. This is a pointwise kernel comparison, not a claim that
individual energy displacements are equal. Integrating \eqref{eq:highdisp}
gives the bound
\[
 \|e^{\lambda P^p}d\Gamma(A)\xi\|
 \le C\int (1+|q|)^{1/2}|\widehat g(q)|d^dq\,
       \sup_{y\ge0}(1+y)e^{-\eta y^p}\,\|e^{\lambda'P^p}\xi\| .
\]
The integral is finite for any compact smooth spatial weight, including those
outside every finite Gevrey class. This is the step that avoids unnecessarily
transferring the temporal Gevrey exponent to the spatial test function.

\subsection{Pairs, closed operator, and the upper bound}
Lemma~\ref{lem:pair} is valid verbatim with $k,l$ replaced in the weights by
$\omega_k,\omega_l$: the annihilation identity uses
$\sum_{i\ne j}\omega_{k_i}\omega_{k_j}\le P_k^2$, and the commutator identity
and weighted Hilbert--Schmidt form bound are dimension independent.
The absolute pair kernel multiplied by $e^{\lambda_0(\omega_k+\omega_l)^p}$
has all three weighted Hilbert--Schmidt norms finite, by \eqref{eq:highB}:
its modulus divided by $\sqrt{\omega_k\omega_l}$ is bounded by
$C e^{-(a-\lambda_0)(\omega_k+\omega_l)^p}$ times the bounded
$|\widehat g(k+l)|$. Any additional factors of $\omega$ in the two other norms
are harmless at infinity and locally integrable. There is no inverse-power
infrared singularity left in these norms, even at $m=0$.
Creation and annihilation change total energy by the sum of the two positive
frequencies; the same weighted argument as in the chiral case therefore gives
\begin{equation}
 \|e^{\lambda P^p}T_{f,g}\xi\|
   \le C_f[1+(s/(e\eta))^s]\|e^{\lambda'P^p}\xi\| .\label{eq:highmap}
\end{equation}
In this expression the $e$ in the denominator is Euler's number and the
constant also depends on $g,d,m,\lambda_0$. Unweighted use of the same estimates
before taking the energy supremum gives $\|T_{f,g}\xi\|\le C\|(1+P)\xi\|$.

For completeness this quadratic expression has essential self-adjointness,
so the upper and lower moments below are for an actual spectral measure.
Take $P+1$ as comparison operator and the stated finite smooth momentum
core for it. On this core the form $i[P,T_{f,g}]$ is represented by the same
quadratic kernels with a factor $i(\omega_k-\omega_l)$ on the transport and
opposite factors of $i(\omega_k+\omega_l)$ on pair creation/annihilation.
It is symmetric and has the same unweighted $(P+1)$-relative norm estimate:
in transport absorb the additional $|\Delta_i|$ by temporal decay, and in the
pairs the extra frequency factor is harmless in the weighted kernel norms.
If a symmetric form operator $S$ on this core obeys $\|S\xi\|\le C\|(P+1)\xi\|$,
then its form satisfies $|\langle\xi,S\xi\rangle|\le C\|(P+1)^{1/2}\xi\|^2$.
Here is the interpolation justification: extend $S$ to $\mathcal D(P+1)$
by the norm bound, preserving symmetry. Compress to the spectral interval
$[1,M]$ of $P+1$; the two operators $S_M(P+1)^{-1}$ and
$(P+1)^{-1}S_M$ on that interval each have norm at most $C$ (by symmetry).
The three-lines theorem applied to $(P+1)^{-z} S_M(P+1)^{z-1}$ bounds
its norm by $C$ at $z=1/2$, since imaginary powers are unitary. Let
$M\to\infty$ on the comparison domain. This proves the form estimate.
Apply it to $S=i[P,T_{f,g}]$. Nelson's commutator theorem (see
\cite[Thm. X.37]{rs}) now gives essential self-adjointness on the core.
All kernel identities used here can be checked there by the convergent
quadratic integrals, including the commutator as a form; no unproved
invariance of the compact momentum core under $T_{f,g}$ is needed.
As before, truncation and smoothing approximate the weighted input domain,
and closedness of the spectral operator and the output weight extends
\eqref{eq:highmap}. Iterating the equally spaced weights proves the factorial
estimate. Markov with even powers gives the stated absolute-value tail
without needing a negative-energy inequality for this direction of the proof.

\subsection{Noncancelling hard paths with small total spatial momentum}
For existence of a sharp example choose the temporal $h$ exactly as in the
construction \eqref{eq:weight}: start with a nonnegative even Gevrey bump and
its autocorrelation, multiply by a small uniformly convergent dyadic cosine
series with coefficients $\kappa e^{-a_0 P_j^p}$, $P_j=2^jP_0$. Rescale the
support so that $f=h^2$ lies in the desired time window. Then
$\widehat h\ge0$, $\widehat h$ is positive near zero, and its lower band bound
is \eqref{eq:bands}. The convolution identity $\widehat f=\widehat h*\widehat h/(2\pi)$
retains nonnegativity and a possibly narrower fixed lower band, with
$\widehat f(\nu)\ge c e^{-a_0 P_j^p}$ for $|\nu-P_j|\le b_0$ by integrating
one factor near zero. The product remains Gevrey-$s$ by the derivative
Leibniz rule. A nonnegative spatial autocorrelation in a small ball gives
one possible fixed $g$ as in the theorem. Its Fourier transform is
nonnegative and strictly positive near zero. The two frequency multipliers
may therefore differ arbitrarily in their high-momentum decay.

With both Fourier transforms real, even and nonnegative, the transport
kernel is nonnegative while the pair kernel is nonpositive. Conjugation by
$a\mapsto ia$ makes all coordinate kernels nonnegative, preserving vacuum
moments. Positivity extends to actual vector powers as in the chiral proof.
For large $P_j$ set $K=P_j/2$. Choose a fixed small vector $q_*=q_0 e_2$,
$q_0>0$, perpendicular to $e_1$ and with $\widehat g$ bounded below around
$q_*$. Take two fixed-radius momentum balls $U_j,V_j$ centered at
$K e_1$ and $-K e_1+q_*$ respectively. Choose their radius sufficiently
small relative to $q_0$ and $b_0$, independent of $j$. Their frequency sums
are within the lower temporal band for all large $j$; their total momentum
is in a fixed neighborhood of $q_*$. On their product,
$|\omega_k-\omega_l|\le O(\text{radius})+O((m^2+q_0^2)/K)$ and $|k+l|\ge q_0/2$,
so $N(k,l)\ge c q_0^2$. Thus the true pair amplitude, though suppressed by
cancellation, is at least $c K^{-1}e^{-a_0 P_j^p}$. No spatial Fourier tail
at large total momentum was required. On $U_j\times U_j$ the transport
kernel is at least $c K$, since its energy and spatial differences are small
and both transforms are positive at zero. Both statements hold at any fixed
mass, including zero; only the two-dimensional spatial plane containing $e_1,e_2$ is needed.

Retain the path in $T_{f,g}^n\Omega$ which creates the pair in $U_j\times V_j$
and repeatedly transports only its first momentum within $U_j$. Every
kernel in the rotated representation is nonnegative, so there is no discarded
cancellation. Integrating over a ball of fixed measure at each iteration gives
\[
 \|T_{f,g}^n\Omega\|^2\ge c C_0^{2n}K^{2n-4}e^{-2a_0P_j^p} .
\]
Optimize by taking $P_j$ dyadically close to the maximizer
$[(n-2)/(a_0p)]^{1/p}$ for $n>2$. As in the chiral case Stirling shows
$\|T_{f,g}^n\Omega\|^2\ge c_3^{2n}(2n)!^s$ for all sufficiently large $n$,
absorbing the fixed power shift into an exponential constant. The choice
of nearly cancelling opposite physical momenta illustrates why spatial
smoothing can be arbitrarily smooth without removing this temporal tail.

Finally the negative spectral support is bounded below for $f=h^2$ and
nonnegative $g$. The flat inertial energy inequality of Fewster--Eveson
\cite[Eq.~(1.7)]{feqei} in spacetime dimension $d+1$ applies at each fixed spatial point
with real smooth time sampling $h$ and fixed $m$; its finite bound is independent
of the point. Integrate against $g\ge0$ on the finite-particle test core,
then use essential self-adjointness to transfer the lower form bound to
the closure. Thus if $X=(T_{f,g})_+$ in the vacuum spectral law, its moment
$\mathbb E X^{2n}\ge c_4^{2n}(2n)!^s$ for all large $n$ after removal of a
bounded negative contribution. The factorial upper bound gives
$\mathbb E X^{4n}\le C_4^{4n}(4n)!^s$. For the nonnegative random variable
$X^{2n}$, Cauchy--Schwarz (or the Paley--Zygmund inequality) now yields
\[
 \Pr\{X^{2n}\ge\tfrac12\mathbb E X^{2n}\}
 \ge \frac{(\mathbb E X^{2n})^2}{4\mathbb E X^{4n}}
 \ge c_5 e^{-C_5 n},
\]
where $(4n)!/(2n)!^2\le2^{4n}$. Also
$(\mathbb E X^{2n}/2)^{1/(2n)}\ge c_6 n^s$ for large $n$. For arbitrary
large $E$ choose $n=\lceil(E/c_6)^{1/s}\rceil$; this proves the lower
bound in \eqref{eq:twotail} for every sufficiently large $E$, not just a
sequence or a contradiction to a stronger upper exponent.
The very same last step applies to the moment bounds of the chiral construction
above, so its vacuum positive tail also satisfies two-sided bounds of this
form. We do not determine a limiting tail constant or use moment determinacy.
\hfill$\square$

\section{Quantitative failure of the sharp-time vacuum variance}\label{sec:sharp}
It is not permissible to substitute $f(t)=\delta(t)$ directly into the
spacetime result. More is true than the failure of the upper-bound proof.
Let $f$ be any real compact smooth function with $\int f=1$, define
$f_\ell(t)=\ell^{-1}f(t/\ell)$, and fix any real nonzero compact smooth
$g$ and mass $m\ge0$. The sharp-time limit of the actual vacuum variance is as follows.
\begin{theorem}[Sharp-time divergence for the complete density]\label{thm:sharp}
Write
\[
 J_g=\int d^dq\,|\widehat g(q)|^2\int_{S^{d-1}}
                 (|q|^2-(n\cdot q)^2)^2 d\Omega(n)>0 .
\]
For $d>2$,
\[
 \lim_{\ell\downarrow0}\ell^{d-2}\,\mathrm{Var}_\Omega(T_{f_\ell,g})
   =\frac{J_g}{32(2\pi)^{2d}}\int_0^\infty s^{d-3}|\widehat f(2s)|^2ds.
\]
For $d=2$,
\[
 \lim_{\ell\downarrow0}\frac{\mathrm{Var}_\Omega(T_{f_\ell,g})}{\log(1/\ell)}
                 =\frac{J_g}{32(2\pi)^{4}}.
\]
The leading constants are independent of the fixed mass. No conclusion about
absence of a self-adjoint sharp-time realization on some other domain follows
from this divergence; in particular infinite variance alone is not absence of
an associated probability law.
\end{theorem}
\begin{proof}
For each fixed $\ell>0$ a compact smooth (not necessarily Gevrey) temporal
weight suffices for the unweighted pair and transport bounds and the Nelson
argument above (the commutator requires only polynomial Fourier decay).
In the vacuum only the pair creation term contributes, so the variance is
$\|B\|_{HS}^2/2$. Change variables to $q=k+l$, $k=rn$, $n\in S^{d-1}$.
For fixed $q,n$ at large $r$, $\omega_k\sim\omega_l\sim r$ and
$\omega_k-\omega_l\to n\cdot q$. By the exact cancellation identity above,
\[
 r^2\frac{N(k,q-k)^2}{\omega_k\omega_{q-k}}
      \longrightarrow \tfrac14(|q|^2-(n\cdot q)^2)^2.
\]
On $r\ge R(q)=2(1+|q|+m)$ the left side is bounded by $C|q|^4$ uniformly,
using $N\le |q|^2/2$. On $r<R(q)$ the kernel bound $N\le2\omega_k\omega_l$
shows the full contribution is at most an integral of a polynomial in
$1+|q|+m$ against $|\widehat g(q)|^2$, uniformly in $\ell$.
For $d>2$, rescale $r=s/\ell$ on the large-radius part: the remaining radial
weight is $s^{d-3}$ and temporal Fourier argument tends to $2s$. Since
$\omega_k+\omega_l\ge r$, rapid Fourier decay gives the integrable dominating
function $C_N |\widehat g(q)|^2|q|^4s^{d-3}(1+s)^{-N}$ for sufficiently large
$N$. Dominated convergence proves the first limit including the prefactor
$c_d^2/8=1/[32(2\pi)^{2d}]$.
For $d=2$ at each fixed $q,n$ the radial integral is logarithmic. Divide by
$\log(1/\ell)$; the part $R(q)\le r\le R'$ with fixed $R'$ vanishes, and for
$r\ge R'$ the preceding large-$r$ coefficient is uniformly close to its limit
at those fixed $q,n$. On $R'\le r\le\tau/\ell$ the temporal factor is uniformly
close to one by choosing $\tau>0$ small and then $\ell$ small, since
$\widehat f(0)=1$ and $\omega_k+\omega_l\le 2r+C_{q,m}$. The remaining part
$r\ge\tau/\ell$ is bounded by a constant depending on $\tau$ via rapid
Fourier decay. The radial integral divided by the logarithm therefore tends
to one times the coefficient. For the $q,n$ integral use the upper bound
$C|q|^4|\widehat g(q)|^2[1+\log(1/\ell)]$ obtained by integrating
$r^{-1}(1+\ell r)^{-N}$ from $R(q)\ge2$. This justifies dominated convergence.
Finally for $q\ne0$ the angular integrand is positive on a set of positive
surface measure, and a nonzero $g$ has nonzero Fourier norm, proving positivity
and finiteness of $J_g$.
\end{proof}
The logarithm in two spatial dimensions and power $\ell^{-(d-2)}$ in higher
spatial dimensions are for the \emph{complete} canonical energy density. Treating
the squared time derivative by itself would miss the exact opposite-momentum
cancellation and give a different ultraviolet power. The divergence proves
that the formal sharp-time pair kernel is not Hilbert--Schmidt and that the
vacuum cannot belong to the domain of an operator acting there by that formal
quadratic expression. It provides no assertion of convergence or nonconvergence
in law, and the spacetime-tail bounds were explicitly at fixed nonzero temporal
and spatial widths.

\section*{Author and AI disclosure}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.
\section*{Data and code availability}
No experimental data are required; the accompanying reproducibility archive contains the supplied check scripts and diagnostic records, not substitutes for the analytic proofs.

\end{document}